\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\hgt}{\operatorname{ht}}
\newcommand{\dpt}{\operatorname{dp}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\title{Root heights, depth, and short braids in Coxeter groups}
\hypersetup{pdftitle={Root heights, depth, and short braids in Coxeter groups},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 26 December 2026}
\maketitle
\begin{abstract}
The height of an element $w$ of a crystallographic Coxeter group is the smallest total height of the positive roots in a factorization of $w$ into reflections. It is at most the length of $w$. Lewis and Tenner proved that if both numbers are equal, then the reduced words for $w$ avoid certain factors $sts$, and they asked whether the converse is true. We show that it is. We prove a stronger bound for the coefficient of every simple root separately. Depth is a similar statistic that uses the depth of a root in place of its height. Here the analogous statement fails: we give an element of the affine symmetric group with three generators that has length $7$ and depth $6$, although no reduced word for it contains a factor $sts$. This gives a negative answer to a question of Bagno, Biagioli, Novick, and Woo, who asked whether the depth of every element is realized by a reduced factorization into reflections. The main results are formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $(W,S)$ be a Coxeter group with finite $S$, let $\ell$ be its length function, and let $T$ be the set of its reflections, that is, of the conjugates of the elements of $S$. Several statistics on $W$ are defined by factorizations into reflections: one assigns a cost to every reflection, and the cost of $w\in W$ is the smallest total cost of a factorization of $w$ into reflections. We consider two of them.

\emph{Height.} Suppose that $W$ is crystallographic and that a crystallographic root system with the simple roots $\alpha_s$ $(s\in S)$ is given, as in \cite[Section~4.2]{lt2}. The \emph{height} $\hgt(t)$ of a reflection $t$ is the sum of the coefficients of its positive root $\beta_t$ in the simple roots. The height $\hgt(w)$ of an element is the cost for these numbers. Since the simple reflections have height~$1$, $\hgt(w)\le\ell(w)$. For different $s,t\in S$ we have
\[
s(\alpha_t)=\alpha_t+d_{s,t}\,\alpha_s
\]
with an integer $d_{s,t}\ge0$. Lewis and Tenner \cite[Proposition~4.5]{lt2} proved that if $\hgt(w)=\ell(w)$, then every factor $sts$ of a reduced word for $w$ satisfies $d_{s,t}\ge2$. In other words, the edge between $s$ and $t$ has the label $\infty$, or the root $\alpha_t$ is longer than $\alpha_s$. They asked whether the converse is true \cite[Question~4.7]{lt2}. It is.

\begin{theorem}\label{thm:main}
Let $W$ be a crystallographic Coxeter group with a crystallographic root system, and let $w\in W$. Then $\hgt(w)=\ell(w)$ if and only if no reduced word for $w$ contains a factor $sts$ with $d_{s,t}=1$.
\end{theorem}

We call $w$ \emph{good} if it satisfies the second condition. If $s$ and $t$ do not commute and $st$ has the finite order $m$, then $m\in\{3,4,6\}$. For $m=3$ we have $d_{s,t}=d_{t,s}=1$. For $m\in\{4,6\}$ one of these numbers is $1$, and both sides of the braid relation contain $sts$ and $tst$. So no side of a braid relation of noncommuting generators is a factor of a reduced word for a good element. Hence any two reduced words for a good element differ only by commutations (good elements are fully commutative), and the number $n_s(w)$ of occurrences of the letter $s$ in a reduced word for $w$ does not depend on the word. We prove the following stronger statement.

\begin{theorem}\label{thm:coef}
Let $w$ be good, and let $w=t_1\cdots t_k$ with reflections $t_i$. Then for every $s\in S$ the coefficient of $\alpha_s$ in $\beta_{t_1}+\dots+\beta_{t_k}$ is at least $n_s(w)$.
\end{theorem}

\emph{Depth.} The \emph{depth} of a reflection $t$ is $\dpt(t)=(\ell(t)+1)/2$, and $\dpt(w)$ is the cost for these numbers \cite{pt,bbnw}. Equivalently, $\dpt(t)$ is the smallest $k$ such that $t=uru^{-1}$ with $r\in S$ and a word $u$ with $k-1$ letters. Again $\dpt(w)\le\ell(w)$. An element is called \emph{short-braid-avoiding} if no reduced word for it contains a factor $sts$ with $s,t\in S$. Bagno, Biagioli, Novick, and Woo say that the depth of $w$ is \emph{realized by a reduced factorization} if $w=t_1\cdots t_k$ with reflections $t_i$ such that $\dpt(w)=\sum\dpt(t_i)$ and $\ell(w)=\sum\ell(t_i)$. They proved that this is true for all elements of the finite groups of types A, B, and~D, and that $\dpt(w)=\ell(w)$ if and only if $w$ is short-braid-avoiding and its depth is realized by a reduced factorization \cite[Theorem~5.1]{bbnw}. They asked whether depth is realized by reduced factorizations in all Coxeter groups \cite[Question~6.5]{bbnw}, and they did not know a counterexample. We give one in an affine group with three generators.

\begin{theorem}\label{thm:depth}
Let $W$ be the affine Weyl group of type $\widetilde A_2$ with the generators $s_0,s_1,s_2$, and let $w=s_0s_1s_2s_0s_1s_2s_0$. Then $w$ is short-braid-avoiding, $\ell(w)=7$, and $\dpt(w)=6$. In particular, the depth of $w$ is not realized by a reduced factorization.
\end{theorem}

So for depth the analogue of Theorem~\ref{thm:main} is false, even in a group with a root system in which all roots have the same length. The reason is that the depth of a root can be smaller than its height. In the simply laced finite groups this does not happen, and we obtain the following corollary. It is known for the types A and D \cite{pt,bbnw}, so it adds the types $E_6$, $E_7$, and $E_8$.

\begin{corollary}\label{cor:fin}
Let $W$ be a finite Weyl group in which all roots have the same length. Then $\dpt(w)=\ell(w)$ if and only if $w$ is short-braid-avoiding.
\end{corollary}

We do not know whether depth is realized by reduced factorizations in the groups of types $E_6$, $E_7$, and $E_8$.

\section{Preliminaries}
Let $L$ be the root lattice with the basis $\{\alpha_s\}$. Let $a_{s,t}=-d_{s,t}$ for $s\ne t$ and $a_{s,s}=2$. For $x=\sum_tx_t\alpha_t\in L$ let $\langle x,s\rangle=\sum_ta_{s,t}x_t$. Then the simple reflections act by $s(x)=x-\langle x,s\rangle\alpha_s$. We use the following well-known facts, where a \emph{root} is a vector $u(\alpha_s)$ with $u\in W$ and $s\in S$, and a root is \emph{positive} if its coefficients are nonnegative.
\begin{enumerate}
\item[(F1)] The action of $W$ on $L$ is faithful \cite[Section~5.4]{hu}. For every root $\beta$ either $\beta$ or $-\beta$ is positive, and the only multiples of $\alpha_s$ that are roots are $\pm\alpha_s$ \cite[Section~5.4]{hu}. The reflection $usu^{-1}$ depends only on the root $u(\alpha_s)$, up to sign, and this gives the bijection $t\mapsto\beta_t$ from reflections to positive roots \cite[Section~5.7]{hu}.
\item[(F2)] There is a $W$-invariant symmetric bilinear form with $(\alpha_s\,|\,\alpha_s)>0$ and $\langle x,s\rangle=2(x\,|\,\alpha_s)/(\alpha_s\,|\,\alpha_s)$. In the notation of \cite[Section~4.2]{lt2} it is the standard form, and $(\alpha_s\,|\,\alpha_s)=c_s^2$.
\item[(F3)] Every word for $w$ contains a reduced word for $w$ as a subword (one can delete letters until the word is reduced) \cite[Section~5.8]{hu}.
\end{enumerate}
By a subword we mean a subsequence, and by a factor a sequence of consecutive letters. Factors of reduced words are reduced. If $z$ is a factor of a reduced word for a good element, then $z$ is a reduced word for a good element, because we can replace the factor by any other reduced word for the same element.

\begin{lemma}\label{lem:step}
Let $\beta$ be a positive root that is not simple. There is an $s\in S$ with $d=\langle\beta,s\rangle>0$. For every such $s$ the vector $\beta'=s(\beta)=\beta-d\alpha_s$ is a positive root.
\end{lemma}
\begin{proof}
Let $\beta=\sum_sx_s\alpha_s$ with $x_s\ge0$. Then $0<(\beta\,|\,\beta)=\sum_sx_s(\beta\,|\,\alpha_s)$. So $(\beta\,|\,\alpha_s)>0$ for some $s$, and $\langle\beta,s\rangle>0$. By (F1), $\beta$ has a positive coefficient at some $\alpha_t$ with $t\ne s$. The root $\beta'$ has the same coefficient there, so it is positive.
\end{proof}

By induction on the height we choose a word $V_\beta$ for the reflection $t$ with $\beta_t=\beta$. If $\beta=\alpha_s$, then $V_\beta=s$. Otherwise we choose $s$ as in Lemma~\ref{lem:step} and put $V_\beta=s\,V_{\beta'}\,s$.

\section{Subwords of the words of reflections}
\begin{lemma}\label{lem:gap}
Let $s\,m\,s$ be a reduced word for a good element such that $s$ does not occur in $m$. Then the sum of $d_{s,r}$ over the letters $r$ of $m$ is at least $2$.
\end{lemma}
\begin{proof}
If the sum is $0$, then $s$ commutes with all letters of $m$, and $s\,m\,s$ is a word for the same element as $m$. So it is not reduced. If the sum is $1$, then $m=m_1\,r\,m_2$, where $d_{s,r}=1$ and $s$ commutes with all letters of $m_1$ and $m_2$. So $m_1\,s\,r\,s\,m_2$ is another reduced word for this element, and it contains the factor $srs$ with $d_{s,r}=1$. This contradicts the assumption that the element is good.
\end{proof}

\begin{lemma}\label{lem:sub}
Let $\beta$ be a positive root, and let $z$ be a subword of $V_\beta$ that is a reduced word for a good element. Then every $j\in S$ occurs in $z$ at most as often as the coefficient of $\alpha_j$ in $\beta$ says.
\end{lemma}
\begin{proof}
We use induction on the height of $\beta$. The claim is clear if $\beta$ is simple. Otherwise let $V_\beta=s\,V_{\beta'}\,s$ and $d=\langle\beta,s\rangle\ge1$ as above. Then $z=z_1z'z_2$, where $z'$ is a subword of $V_{\beta'}$ and each of $z_1$ and $z_2$ is empty or $s$. The word $z'$ is a factor of $z$, so the induction hypothesis applies to $z'$ and $\beta'$. We write $n_j$ for the number of letters $j$ in $z'$, and $\beta'=\sum_jx_j\alpha_j$. So $n_j\le x_j$ for all $j$.

For $j\ne s$ the coefficient of $\alpha_j$ in $\beta$ is $x_j$, and $j$ occurs $n_j$ times in $z$. For $j=s$ the coefficient of $\alpha_s$ in $\beta$ is $x_s+d$. If the claim is false, then $s$ occurs more than $x_s+d$ times in $z$. It occurs at most $n_s+2\le x_s+2$ times, so $d=1$, $n_s=x_s$, and $z=s\,z'\,s$.

The letter $s$ occurs $x_s+2$ times in $z$, at the first and at the last place, among others. So there are $x_s+1$ gaps between consecutive occurrences. For each gap $m$ the word $s\,m\,s$ is a factor of $z$, and Lemma~\ref{lem:gap} applies. We take the sum over all gaps and obtain
\[
2x_s+2\le\sum_{r\ne s}d_{s,r}n_r\le\sum_{r\ne s}d_{s,r}x_r=2x_s-\langle\beta',s\rangle .
\]
But $\langle\beta',s\rangle=\langle\beta,s\rangle-2d=-1$, so the right-hand side is $2x_s+1$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:coef}]
Let $\beta_i=\beta_{t_i}$. The word $V_{\beta_1}\cdots V_{\beta_k}$ is a word for $w$. By (F3) it contains a reduced word $z$ for $w$ as a subword. So $z=z_1\cdots z_k$, where $z_i$ is a subword of $V_{\beta_i}$. The words $z_i$ are factors of a reduced word for the good element $w$, so they are reduced words for good elements. By Lemma~\ref{lem:sub} the letter $s$ occurs in $z_i$ at most as often as the coefficient of $\alpha_s$ in $\beta_i$ says. The claim follows when we take the sum over $i$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $w$ be good. We take the sum over all $s\in S$ in Theorem~\ref{thm:coef} and obtain $\sum_i\hgt(t_i)\ge\sum_sn_s(w)=\ell(w)$ for all factorizations. So $\hgt(w)\ge\ell(w)$.

The other direction is \cite[Proposition~4.5]{lt2}: if a reduced word for $w$ contains a factor $sts$ with $d_{s,t}=1$, then we replace this factor by the reflection $sts$, whose positive root is $\alpha_t+\alpha_s$. The total height is $\ell(w)-1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:fin}]
If a reduced word for $w$ contains $sts$, then $s$ and $t$ do not commute (otherwise $sts=t$), and $\dpt(sts)=2$. So $\dpt(w)<\ell(w)$. For the converse we show that $\dpt(t)=\hgt(t)$ for all reflections $t$. Then the claim follows from Theorem~\ref{thm:main}, because $d_{s,t}\in\{0,1\}$ in these groups, so that the good elements are the short-braid-avoiding elements.

Let $\beta=\beta_t$ and $t=uru^{-1}$ with $r\in S$ and a word $u$ with $\dpt(t)-1$ letters. Then $\pm\beta=u(\alpha_r)$. If $\gamma$ is a root and $s\in S$ with $\gamma\ne\pm\alpha_s$, then $\langle\gamma,s\rangle\in\{-1,0,1\}$, because all roots have the same length and the form is positive definite. Moreover, $s(\gamma)$ has the same sign as $\gamma$ in this case, and $s(\pm\alpha_s)=\mp\alpha_s$. So every letter increases the absolute value of the height by at most $1$, and $\hgt(t)\le\dpt(t)$. On the other hand, the words $V_\beta$ show that $\dpt(t)\le\hgt(t)$, because every step in Lemma~\ref{lem:step} makes the height smaller by at least~$1$.
\end{proof}

\section{Depth in type \texorpdfstring{$\widetilde A_2$}{affine A2}}
\begin{proof}[Proof of Theorem~\ref{thm:depth}]
We write $0,1,2$ for the generators. No two of them commute, and $d_{s,t}=1$ for all $s\ne t$. We have
\begin{align*}
\alpha_0&\xrightarrow{\,0\,}-\alpha_0, & \alpha_1&\xrightarrow{\,0\,}\alpha_0+\alpha_1, & \alpha_2&\xrightarrow{\,0\,}\alpha_0+\alpha_2 ,
\end{align*}
and the other two generators act in the same way up to a cyclic shift.

\emph{Length.} We show that the word $0120120$ is reduced. For the beginnings $p$ of this word with $1\le|p|\le6$ and the next letter $y$ we compute $p(\alpha_y)$:
\[
\begin{array}{c|cccccc}
p&0&01&012&0120&01201&012012\\\hline
y&1&2&0&1&2&0\\
p(\alpha_y)&(1,1,0)&(2,1,1)&(2,2,1)&(3,2,2)&(3,3,2)&(4,3,3)
\end{array}
\]
where $(x_0,x_1,x_2)$ stands for $x_0\alpha_0+x_1\alpha_1+x_2\alpha_2$. All these roots are positive, so the length increases with each letter \cite[Section~5.4]{hu}, and $\ell(w)=7$.

\emph{Short braids.} The word contains no factor $sts$ and no two adjacent equal letters, and no generators commute. So no braid relation can be applied to it. By the theorem of Matsumoto and Tits it is the only reduced word for $w$. Hence $w$ is short-braid-avoiding.

\emph{Depth.} Let
\[
t_1=010,\qquad t_2=2,\qquad t_3=01210 .
\]
These are reflections with $\dpt(t_1)\le2$, $\dpt(t_2)=1$, and $\dpt(t_3)\le3$. Moreover
\[
t_1t_2t_3=010\,2\,01210=w .
\]
Both sides act on the simple roots in the same way:
\[
\alpha_0\mapsto-4\alpha_0-3\alpha_1-3\alpha_2,\qquad\alpha_1\mapsto4\alpha_0+4\alpha_1+3\alpha_2,\qquad\alpha_2\mapsto\alpha_0+\alpha_2 .
\]
So $\dpt(w)\le6$.

If $w=t_1\cdots t_k$ is a factorization with $\ell(w)=\sum\ell(t_i)$, then the reduced words for the $t_i$ form a reduced word for $w$. A reflection $t_i$ that is not simple has a reduced word of odd length at least $3$ that is a palindrome \cite{bbnw}, and it contains a factor $sts$ in the middle. So all $t_i$ are simple, and the total depth is $7$. Hence the depth of $w$ is not realized by a reduced factorization.

It remains to show that $\dpt(w)\ge6$. Suppose that $w=t_1\cdots t_k$ with $\sum\dpt(t_i)\le5$. Since $\ell(w)$ is odd, $k$ is odd. We have $7\le\sum\ell(t_i)=\sum(2\dpt(t_i)-1)\le10-k$. So $k\le3$. If $k=1$, then $w=w^{-1}$, and the reversed word $0210210$ is another reduced word for $w$, a contradiction. So $k=3$, and $\sum\ell(t_i)=7=\ell(w)$. As we have seen, then the total depth is $7$, a contradiction.
\end{proof}

\section{Formalization and checks}
\begin{sloppypar}
Theorem~\ref{thm:main}, the bound of Theorem~\ref{thm:coef}, and the main part of Theorem~\ref{thm:depth} are formalized in Lean~4 \cite{lean} with Mathlib \cite{mathlib}. The files are in the repository
\end{sloppypar}
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
\begin{sloppypar}\noindent
(commit \texttt{124cea921ef83d6fb3ffa7fefb85ef33934693fe}). The main definitions and statements are as follows, with some symbols written in ASCII. Here $A$ is the matrix $(a_{s,t})$, and \texttt{act A w} is the action of the word \texttt{w} on $L=\Z^S$.
\end{sloppypar}
{\small
\begin{verbatim}
structure Cartan (A : Matrix S S Int) (d : S -> Int) : Prop where
  diag : forall i, A i i = 2
  off : forall i j, i != j -> A i j <= 0
  pos : forall i, 0 < d i
  sym : forall i j, d i * A i j = d j * A j i

def Red (A : Matrix S S Int) (w : List S) : Prop :=
  forall v : List S, act A v = act A w -> w.length <= v.length

def Good (A : Matrix S S Int) (w : List S) : Prop :=
  forall v, act A v = act A w -> Red A v ->
    forall a b s r, v = a ++ [s, r, s] ++ b -> A s r != -1

def IsRefl (A : Matrix S S Int) (t : (S -> Int) -> S -> Int)
    (b : S -> Int) : Prop :=
  exists u i, t = act A (u ++ i :: u.reverse) /\
    b = act A u (al i) /\ 0 <= b

theorem GoodWord.height_eq_length_iff (h : Cartan A d) {w : List S}
    (hr : Red A w) :
    Good A w <-> IsLeast {c : Int |
      exists l : List (((S -> Int) -> S -> Int) * (S -> Int)),
        (forall p in l, IsRefl A p.1 p.2) /\ comp l = act A w /\
        (l.map fun p => ht p.2).sum = c} w.length

theorem GoodWord.depth_not_reduced :
    Red A2 w7 /\ w7.length = 7 /\
    (exists l : List (List (Fin 3) * Fin 3),
      act A2 (l.map fun p => p.1 ++ p.2 :: p.1.reverse).flatten
        = act A2 w7 /\
      (l.map fun p => p.1.length + 1).sum = 6) /\
    forall l : List (List (Fin 3)),
      (forall v in l, Red A2 v /\
        exists u i, act A2 v = act A2 (u ++ i :: u.reverse)) ->
      act A2 l.flatten = act A2 w7 -> (l.map List.length).sum = 7 ->
      (l.map fun v => (v.length + 1) / 2).sum = 7
\end{verbatim}
}
\begin{sloppypar}
The formalization works with the action of words on the root lattice in place of the group $W$, so that the faithfulness in (F1) is not needed. It follows from (F1) that the statements are about $W$. The numbers \texttt{d i} are proportional to $(\alpha_s\,|\,\alpha_s)$. Every crystallographic root system gives a matrix with these properties, and the formal statement also covers all other symmetrizable generalized Cartan matrices. The other statement in (F1), that every root is positive or negative, is proved in \texttt{WoPos.lean} (\texttt{nonneg\_or}), and (F3) is \texttt{red\_sublist}. Lemma~\ref{lem:gap} is \texttt{gap}, and Lemma~\ref{lem:sub} is part of \texttt{refl\_word}. Theorem~\ref{thm:coef} is \texttt{good\_count}. There the letters are counted in some reduced word for the element. In \texttt{depth\_not\_reduced}, \texttt{w7} is the word $0120120$. The third part says that $\dpt(w)\le6$, because $\dpt(uru^{-1})\le|u|+1$, and the last part says that a factorization with $\sum\ell(t_i)=7$ has total depth $7$. The theorem \texttt{w7\_avoid} says that $w$ is short-braid-avoiding. The equality $\dpt(w)=6$, Corollary~\ref{cor:fin}, and the fact that good elements are fully commutative are not formalized.
\end{sloppypar}

{\raggedright The files are \path{Proofs/WoBase.lean}, \path{Proofs/WoPos.lean}, \path{Proofs/WoDel.lean}, \path{Proofs/WoMain.lean}, and \path{Proofs/WoDepth.lean}. The file \path{Proofs/Check/ShortBraid.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.\par}

Before we had the proof, we tested the converse of \cite[Proposition~4.5]{lt2} by computer for $28$ generalized Cartan matrices of rank at most~$6$. We used Dijkstra's algorithm to compute the heights of all elements of small height, and of all elements for the types $A_4$, $B_3$, $C_3$, $D_4$, $D_5$, $E_6$, $F_4$, and $G_2$. A variant of this program for the depth found short-braid-avoiding elements with $\dpt(w)<\ell(w)$, for example in type $\widetilde A_3$. An independent program that uses affine permutations found such elements in types $\widetilde A_2$ and $\widetilde A_3$. We searched for earlier answers to the two questions on 26 December 2026 (arXiv, OpenAlex, Semantic Scholar, Zenodo, and GitHub) and found none.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic; Version~1 was reviewed with Gemini, Google) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}